\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.75cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Splitting strata and marked tangent cones of degenerate Laplace clusters},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title{Splitting strata and marked tangent cones of degenerate Laplace clusters}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Fl}{\operatorname{Fl}}
\newcommand{\tr}{\operatorname{tr}}
\begin{document}
\begin{abstract}
At an isolated multiple positive eigenvalue on a closed manifold we describe the local frontier, finite-order homotopy and tangent cone of each ordered splitting stratum. A prescribed continuous family of real orthogonal flags lifts relatively over every compact parameter space of a fixed finite dimension. On flat two-tori the complement of the full-multiplicity tangent cone inside a one-simple-eigenvalue splitting cone has first nonzero reduced homology in degree one more than the corank, with group \(\mathbb Z/2\), distinguishing the marked pairs at unstable and regular metrics.
\end{abstract}
\maketitle
\section{Introduction}
Multiplicity is a natural feature of the Laplace spectrum on symmetric spaces. Under metric perturbations it is exceptional: Uhlenbeck's generic simplicity theorem \cite{Uhl} concerns the prevalence of simple spectra, whereas Arnold transversality concerns the local geometry of the multiple-eigenvalue locus. The strong Arnold hypothesis formalized by Colin de Verdi\`ere \cite{CdV} models a cluster by the eigenvalues of a submersive symmetric matrix family. It gives the codimension of a multiplicity condition and controls how eigenvalues split. Besson's characterization of transversality failure and the recent results of Greilhuber and Kepplinger \cite{GK} show why the unstable case is particularly interesting: transversality can fail at specific symmetric metrics, even though failure occurs on a set of infinite codimension in metric space.

Question~4.8 of \cite{GK} asks for the local behavior of a multiple eigenvalue when this matrix differential is not onto, including the geometry of partial splitting and the tangent cone. Nifa \cite[Theorems 3.4, 6.6--6.8, 8.4--8.5 and 8.10]{Nifa} establishes indefinite second variation, the criterion for the full-multiplicity locus to be a submanifold, its tangent cone, and relative lifting for the quadratic model and for nonlinear maps of corank one. Building on these results, we study all ordered partitions at arbitrary finite corank. The principal conclusions are a finite-dimensional relative lifting property, a two-jet criterion for tangent velocities of every splitting layer, and an explicit homological invariant for marked pairs of tangent cones on flat two-tori. In particular, the topology of the marked cone pair can change even when the fundamental group of the actual splitting stratum agrees with that of the stable model.

Let \(M\) be a closed, connected smooth manifold of dimension \(n\ge2\). Fix a smooth metric \(g\) and a spectrally isolated eigenvalue \(\lambda>0\) of multiplicity \(m\) of the nonnegative Laplace--Beltrami operator \(\Delta_g=-\operatorname{div}_g\nabla_g\). We vary either all metrics or the global conformal class in the \(C^k\) topology, for an integer \(k\ge2\), or in the \(C^\infty\) topology. Identify the varying \(L^2\) spaces with \(L^2(M,g)\) by multiplying by the square root of the volume-density ratio. Project an orthonormal basis of the old eigenspace into the moving window and multiply by the inverse square root of its Gram matrix. In this frame the cluster is represented by \(\lambda I+F(x)\), with \(x=0\) representing \(g\). The map is analytic in the Banach chart: the perturbed operator from \(H^2\) to \(L^2\) depends analytically on the metric, and the resolvent on an isolating contour is given by a norm-convergent Neumann expansion. Contour integration and finite-dimensional orthogonalization preserve analyticity.

Write \(\Gamma=F-m^{-1}\tr(F)I\), with target \(W=\Sym^0_m\), the real trace-free symmetric matrices equipped with the Frobenius inner product. Set
\[
 A=D\Gamma(0),\quad R=\operatorname{im} A,\quad K=\ker A,\quad
 C=R^\perp,\qquad Q(v)=\tfrac12P_C D^2\Gamma(0)[v,v],
\]
where \(P_R\) and \(P_C\) are orthogonal projections in \(W\). For an ordered partition \(\pi=(m_1,\dots,m_b)\) of \(m\), let \(\Sigma_\pi\subset W\) consist of matrices whose distinct eigenvalues, in increasing order, have multiplicities \(m_1,\ldots,m_b\). Write \(S_\pi=\Gamma^{-1}(\Sigma_\pi)\). The specified-gap space requires strict gaps at the partial sums \(m_1+\cdots+m_i\), \(i<b\), without imposing equality inside the blocks. Both sets carry a continuous map to the real orthogonal flag manifold of ordered spectral blocks.

\begin{theorem}\label{main}
Given any integer \(r\ge0\), arbitrarily small neighborhoods \(U\) of the reference metric work simultaneously for all partitions as follows.
\begin{enumerate}
\item The regular part of \(S_\pi\cap U\), where \(D\Gamma\) is onto, is relatively dense and has codimension \(\sum_i(m_i(m_i+1)/2-1)\). The relative closure of the stratum in \(U\) is the union of the layers obtained by consecutive block mergers, including the original layer.
\item From either the exact stratum or the specified-gap space in \(U\), the flag map to \(\Fl_\pi=O(m)/\prod_iO(m_i)\) has the following relative lifting property. For a compact metric parameter space of covering dimension at most \(r\), a continuous flag family and any lift over a closed subset extend to a continuous lift over the whole space, regular off the prescribed subset.
\item The flag map induces isomorphisms on \(\pi_j\) for \(j<r\) and surjections for \(j=r\), with compatible basepoints (for \(j=0\) this refers to path components).
\end{enumerate}
\end{theorem}

The neighborhoods may be chosen according to the parameter dimension \(r\), giving finite-order homotopy approximations. Prescribing the entire cluster, including the common shift, uses \(F\) in place of \(\Gamma\). Section~2 develops the relative lifting argument from the indefinite Hessian, and applies it to the ordered strata. Section~3 derives the exact velocity criterion for semialgebraic cones. Section~4 computes the marked tangent-cone invariant for flat tori.

\section{Indefinite Hessian and relative lifting}
The complementary Hessian controls the directions absent from the first variation. We first recall its known infinite-index property in the normalization of our cluster map; this will be the input for lifting continuous families at arbitrary corank.

\begin{lemma}\label{inertia}
For every \(c\ne0\) in \(C\), \(\langle c,Q\rangle|_K\) has infinite positive and negative index. The analogous assertion holds for the full map \(F\).
\end{lemma}

\begin{proof}
The assertion is a case of \cite[Theorem 3.4]{Nifa}. We give the conformal computation because it fixes the quadratic form and the sign conventions. Constant scaling puts \(I\) in the image of \(DF(0)\), so the cokernels of \(F\) and \(\Gamma\) coincide as trace-free matrices. For \(g_f=e^{2f}g\) set \(\phi=e^{(n-2)f/2}\). Testing on \(w/\phi\) transforms the energy minus \(\lambda\) times mass, by integration by parts, into the form of
\[
 \Delta_g-\lambda+V_f,\qquad
 V_f=-\phi^{-1}\Delta_g\phi-\lambda(e^{2f}-1),
\]
with transformed mass \(\int_M e^{2f}w^2\,dv_g\). The potential has first derivative
\[
 L=-\tfrac{n-2}{2}\Delta_g-2\lambda,\qquad
 \langle Lf,f\rangle_{L^2}\le -2\lambda\|f\|_{L^2}^2 .
\]
Since \(n\ge2\) and \(\lambda>0\), the spectral resolution and elliptic regularity give an inverse on \(C^\infty(M)\); at \(n=2\) it is just the inverse of multiplication by \(-2\lambda\). It suffices to use smooth test potentials \(v\), with \(f=L^{-1}v\) smooth, because arbitrarily large definite subspaces of smooth variations also give arbitrarily large definite subspaces in every \(C^k\) chart, including \(k=2\).

Let \(P\) be the orthogonal projection onto the old eigenspace, \(T\) the inverse of \(\Delta_g-\lambda\) on its orthogonal complement extended by zero on the eigenspace, and \(u_i\) the real orthonormal eigenbasis. The first variation in direction \(L^{-1}v\) is \(PvP\), where \(v\) also denotes multiplication. Consequently the kernel \(k_c(x,y)=\sum_{i,j}c_{ij}u_i(x)u_j(y)\) of a cokernel matrix vanishes on the diagonal. Impose \(PvP=0\). Along the conformal variation, the complementary first-order change in the moving basis vectors is \(-T(vu_i)\). Compressing the second-order equation to the eigenspace gives
\[
 \big\langle c,\tfrac12D^2F(0)[h,h]\big\rangle
 =-\sum_{i,j}c_{ij}\langle vu_i,T(vu_j)\rangle,\qquad
 h=2(L^{-1}v)g.
\]
Indeed the second potential term is annihilated by \(k_c(x,x)=0\). The changing mass multiplies the vanishing first-order cluster displacement, and the derivative of a change of frame contributes nothing when this first-order matrix is zero. Pairing the trace-free projection gives the same identity.

We test this expression on high-frequency localized functions. Orthonormality gives \(\|k_c\|_{L^2(M\times M)}^2=\sum_{i,j}c_{ij}^2>0\). For at least one \(x\), \(k_c(x,\cdot)\) is therefore nonzero. Strong unique continuation for its eigenvalue equation implies that the least transverse order of vanishing along the diagonal, denoted \(\ell\), is finite. In a coordinate patch write
\[
 k_c(x,x+\eta)=P_x(\eta)+O(|\eta|^{\ell+1}),
\]
where \(P_x\) is homogeneous of degree \(\ell\), nonzero on some open set, and all lower transverse coefficients vanish identically. Symmetry of \(k_c\) gives \(P_x(\eta)=P_x(-\eta)\), by exchanging the variables and comparing the first surviving degree; hence \(\ell\ge2\) is even. The eigenvalue equation in the second variable makes \(P_x\) harmonic with respect to the metric at \(x\), by comparison of terms of degree \(\ell-2\). A nonzero such polynomial has both signs on the unit sphere because its spherical mean is zero.

For \(v=\chi\cos(\tau x\cdot\xi)\), with a smooth real cutoff \(\chi\) compactly supported in the patch and \(\xi\ne0\), the complementary inverse has the contraction
\begin{equation}\label{osc}
 \sum_{i,j}c_{ij}\langle vu_i,T(vu_j)\rangle
 =\frac{(-1)^{\ell/2}2^{\ell-1}\ell!}{\tau^{\ell+2}}
  \int \chi^2 P_x(\xi^\sharp)|\xi|_g^{-2\ell-2}\,dv_g
  +O(\tau^{-\ell-3}).
\end{equation}
Here is a derivation of the coefficient. Conjugating \(\Delta_g-\lambda\) by the phase \(e^{i\tau x\cdot\xi}\) gives \(\tau^2p+\tau L_1+L_0\), with \(p=|\xi|_g^2\), first-order part of \(L_1\) equal to \(-2i g^{ab}\xi_a\partial_b\), and \(L_0=\Delta_g-\lambda\). For an input amplitude \(a\), substitute
\[
 e^{i\tau x\cdot\xi}\sum_{j=0}^{\ell+2}\tau^{-2-j}a_j,\qquad
 a_{-1}=0,\quad a_0=a/p,\quad
 a_j=-p^{-1}(L_1a_{j-1}+L_0a_{j-2}).
\]
The residual is \(O(\tau^{-\ell-3})\) in \(L^2\); the finite-rank projection onto the old eigenspace of the approximate solution decays to arbitrary order by nonstationary phase, and the bounded complementary inverse controls the remaining error. The highest amplitude-derivative part of \(a_j\) is the homogeneous degree-\(j\) Taylor term of \(p(x,\xi+\eta)^{-1}\), with \(\eta\) replaced by \(-i\partial_x\) acting only on \(a\). Explicitly it is
\[
 \sum_{|\alpha|=j}
 \frac{(-i)^j}{\alpha!}\partial_\xi^\alpha(p^{-1})
 \,\partial_x^\alpha a .
\]
On taking amplitudes \(\chi u_j\) and contracting with \(\chi u_i\) against \(c_{ij}\), all terms with fewer than \(\ell\) eigenfunction derivatives vanish. The first surviving contraction is \((-i)^\ell\chi^2P_x(\partial_\xi)p^{-1}\). Differentiating \(p^{-1}\) with coefficients fixed at \(x\), all terms containing a metric trace vanish by harmonicity; the surviving term is
\((-2)^\ell\ell!P_x(\xi^\sharp)|\xi|_g^{-2\ell-2}\).
The two nonoscillating products in the cosine expansion supply the factor \(1/2\); the other two decay by integration by parts. This proves \eqref{osc}.

In the open set where \(P_x\ne0\), take any prescribed number of disjoint small patches, choosing the directions and cutoffs to make the leading integral have the desired fixed sign in every patch. Cross terms between patches decay to arbitrary order, since the reduced inverse is smooth off the diagonal. For sufficiently large \(\tau\) these test functions span a definite subspace. The finite constraints \(PvP=0\) cost at most \(m(m+1)/2\) dimensions. Arbitrarily large definite subspaces of either sign therefore remain, and their smooth conformal variations lie in the first-order kernel of the full map. This proves the assertion for both choices of metric space and for both cluster maps.
\end{proof}

We now use the index condition to construct a correction mechanism for arbitrary finite corank. In addition to attaining the target, the corrections must vary continuously with the parameter and preserve the prescribed values on a closed subset. For the next lemma \(F\) denotes an abstract map germ; its associated \(A,R,K,C,Q\) are defined as above using \(F\).

\begin{lemma}\label{lift}
Let \(F:E\to W\) be a \(C^2\) germ at zero, \(F(0)=0\), from a real Banach space to a Euclidean space. Suppose the cokernel Hessian satisfies
\(\operatorname{ind}_\pm(\langle c,Q\rangle|_K)=\infty\) for every \(0\ne c\in C\).
Given \(r\), arbitrarily small open neighborhoods \(U\) of zero and balls \(D=F(U)\) have the following property: a continuous target \(f:\mathcal P\to D\) on a compact metric space of covering dimension at most \(r\), with any continuous lift on a closed subset \(\mathcal B\subset\mathcal P\) into \(U\), admits a continuous lift into \(U\) regular on \(\mathcal P\setminus\mathcal B\).
\end{lemma}

\begin{proof}
\emph{Quadratic blocks.}
In local coordinates \(F(a,z)=(a,G(a,z))\) with \(z\in K\), \(a\in R\), \(DG(0)=0\); these coordinates use the range component of \(F\) and a projection onto \(K\). The \(zz\) quadratic part of \(G\) is \(Q|_K\). Write \(d=\dim C\); for \(d=0\) a product of balls gives the result by convex extension in \(K\). Suppose \(d>0\).

In any finite-codimensional subspace of \(K\) the infinite-index condition persists. Compactness of the unit sphere in \(C^*\) gives a finite-dimensional subspace \(V\) with a Euclidean inner product and an \(\epsilon>0\) such that every unit functional has \(\ell Q\le-\epsilon\) on the unit sphere of some \((d+2)\)-dimensional subspace of \(V\). For \(|y|<\epsilon/3\), minimize \(|Q(w)-y|^2\) on the closed unit ball of \(V\). If the residual is nonzero, use its unit direction as the functional and choose in the corresponding negative subspace a unit vector \(h\perp w\) with \(DQ(w)h=0\). In the interior, \(w+th\) decreases the objective since its quadratic coefficient is \(2\langle Q(w)-y,Q(h)\rangle<0\). On the boundary use \(w\cos t+h\sin t\). Comparison with zero gives \(|Q(w)|\le2|y|\); the quadratic coefficient is now \(2\langle Q(w)-y,Q(h)-Q(w)\rangle<0\), since \(\ell Q(h)\le-\epsilon\) and \(|Q(w)|<2\epsilon/3\). Thus the minimum has zero residual. Homogeneity gives the same surjectivity for arbitrary \(y\in C\).

Iterating this construction with all past polarization pairings set to zero gives any finite number \(N\) of mutually \(Q\)-orthogonal blocks \(q^\pm_{ij}\) satisfying \(Q(q^\pm_{ij})=\pm e_j\), where \((e_j)_{j=1}^d\) is an orthonormal basis of \(C\). Pairing with each block separately proves their linear independence. For a unit mixing vector \(\omega\in\mathbb R^N\) define
\begin{equation}\label{blocks}
 J_\omega(w)=\tfrac12\sum_{i,j}\omega_i
              [(1+w_j)q^+_{ij}+(1-w_j)q^-_{ij}] .
\end{equation}
Orthogonality gives \(Q(J_\omega(w))=w\). Give their span \(V_*\) the inner product making these vectors orthonormal, so that
\(|J_\omega(w)|^2=(d+|w|^2)/2\).
Choose a bounded projection \(\Pi\) onto \(V_*\) and use the equivalent kernel norm squared \(|\Pi z|^2+\|(1-\Pi)z\|^2\).

\emph{Approximate kernel selection.}
Let \(L(x):\mathbb R^N\to\mathbb R^q\) be a continuous matrix function on an open subset of \(\mathcal P\), with \(N=(r+1)(q+1)\). Given \(\zeta>0\), we construct a continuous unit vector \(\omega(x)\) with \(|L(x)\omega(x)|<\zeta\). Refine a cover of matrix oscillation less than \(\zeta/\sqrt{r+1}\) to a locally finite open cover of multiplicity at most \(r+1\), with subordinated partition of unity \((\varphi_i)\). For each finite nonempty index set \(I\) put
\[
 \rho_I=(\min_{i\in I}\varphi_i-\max_{j\notin I}\varphi_j)_+ ,
\]
where the empty maximum is zero. Positive sets of the same cardinality are disjoint: if \(\rho_I,\rho_{I'}>0\) and \(I\ne I'\) have equal size, taking one index in each set difference gives contradictory strict inequalities. These functions are locally finite and at each point at least one is positive, by choosing the set of all positive weights at that point. Split the \(N\) coordinates into \(r+1\) blocks of dimension \(q+1\). At one point in each nonempty positive set, choose a unit kernel vector \(\omega_I\) supported in block \(|I|\). For any other point in that set both lie in the same small-oscillation cover member indexed by an element of \(I\). Hence
\[
 \omega(x)=\frac{\sum_I\rho_I(x)\omega_I}
                 {(\sum_I\rho_I(x)^2)^{1/2}}
\]
is continuous and has unit length, and Cauchy--Schwarz gives the required error bound. The orthogonal coordinate blocks thus supply a continuous approximate kernel vector despite changes of rank.

\emph{Neighborhood and relative correction.}
Take \(q=(d+1)^2\) and the corresponding \(N\) in \eqref{blocks}. Put \(M_0=\sqrt{(d+1)/2}\). Choose \(\sigma M_0\le1/4\), then \(\delta>0\) such that \(4\delta/\sigma^2<1/4\), and finally \(\rho>0\) sufficiently small. Take
\[
 D=B_W(0,\delta\rho^2),\qquad
 U=\{(a,z):\|z\|<\rho,\ F(a,z)\in D\}
\]
inside a chart containing \(|a|\le\delta\rho^2,\|z\|\le2\rho\).
Write \(f=(a,y)\). Extend the prescribed kernel coordinate from \(\mathcal B\) into the open convex ball \(\|z\|<\rho\) by convex-hull extension; denote it by \(z\). Choose \(\theta\) as the sum of \(|G(a,z)-y|/(\delta\rho^2)\) and the distance to \(\mathcal B\), truncated at one. Then \(\theta=0\) precisely on \(\mathcal B\), and \(|G(a,z)-y|\le\theta\delta\rho^2\) when \(\theta<1\). When \(\mathcal B\) is empty set \(z=0,\theta=1\). Set \(z_0=(1-\theta)z\).

We claim
\begin{equation}\label{residual}
 |G(a,z_0)-y|\le4\delta\rho^2\theta .
\end{equation}
For \(\theta=1\), use \(G(a,0)=O(|a|^2)\) and \(|y|\le\delta\rho^2\). Otherwise put \(s=1-\theta\) and \(g(s)=G(a,sz)-s^2G(a,z)\). Its derivative is \(o(\rho^2)\) uniformly for \(0\le s\le1\): the leading quadratic term in \(z\) cancels, terms involving \(a\) are \(O(\rho^3)\), and the \(C^2\) Taylor remainder and its first derivative give \(o(\rho^2)\). Since \(g(1)=0\), shrink \(\rho\) to get \(|g(s)|\le\delta\rho^2\theta\). Therefore
\[
\begin{split}
 |G(a,sz)-y|&\le s^2|G(a,z)-y|+(1-s^2)|y|+|g(s)|\\
             &\le(1+2+1)\delta\rho^2\theta .
\end{split}
\]
This proves \eqref{residual}.

Off \(\mathcal B\) put \(h=\sigma\rho\sqrt\theta\). Apply approximate kernel selection to the list of all affine coefficients in \(w\) of
\[
 h^{-1}D_zG(a,z_0)J_\omega(w),\qquad
 h^{-1}\langle\Pi z_0,J_\omega(w)\rangle .
\]
There are \(q=(d+1)^2\) coefficients, linear in \(\omega\). Choose \(\zeta>0\) sufficiently small. Taylor's integral formula gives, for \(|w|\le1\),
\begin{equation}\label{corr}
 h^{-2}\{G(a,z_0+hJ_\omega(w))-G(a,z_0)\}
       =w+\mathcal E(w),\qquad \|\mathcal E\|_{C^1}<1/4.
\end{equation}
The affine coefficient bound makes the linear contribution and its derivative \(O(\zeta)\). The quadratic contribution is \(Q(J_\omega(w))=w\), and continuity of \(D^2G\) on the shrinking coordinate box makes the error and its first \(w\)-derivative \(o(1)\) uniformly as \(0<h\le\sigma\rho\); for the derivative use the integral of \(D^2G\) along the same segment. By \eqref{residual}, the required right-hand side in \eqref{corr} has norm at most \(4\delta/\sigma^2<1/4\). Subtracting \(\mathcal E(w)\) gives a contraction of the closed unit ball into itself, with a unique continuous fixed point and an invertible derivative of the map in \eqref{corr}. The fixed point yields the prescribed complementary value and hence a regular lift. Its new coordinate has norm squared at most
\[
 (1-\theta)^2\rho^2+(M_0^2+4\zeta)h^2<\rho^2.
\]
For the inequality, expand the Euclidean projected norm, use the second coefficient bound above for the cross term, and choose \(\zeta\) so that \((M_0^2+4\zeta)\sigma^2<1\). This fits inside the squared-norm budget \(\theta(2-\theta)\rho^2\). At \(\mathcal B\), \(h\to0\) and the prescribed data are recovered continuously. Applying this construction to a one-point parameter proves \(F(U)=D\).

For the smooth spectral parameter spaces, every prescribed \(C^\infty\) neighborhood contains a ball defined by a sufficiently high finite \(C^k\) norm, intersected with the smooth space. Finite-dimensional complements and quadratic blocks can all be chosen smooth: smooth variations are dense in the finite-norm space, first-order finite linear constraints admit smooth finite-dimensional complements, and the index calculation above supplies smooth definite subspaces. Convex-hull extension is performed in the smooth locally convex kernel; the projection and finite-dimensional corrections are continuous in every smooth seminorm. The same construction thus gives the relative assertion in the \(C^\infty\) topology.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Take lifting neighborhoods for \(\Gamma\) with parameter bound \(\max(1,r)\). The matrix layer is the product of its flag manifold and its open chamber of trace-free ordered block eigenvalues. Riesz projections give smooth local flags. Its dimension is \(\sum_{i<j}m_i m_j+b-1\), so subtracting from \(m(m+1)/2-1\) gives the asserted codimension. The same codimension holds on a regular preimage by a right-inverse chart.

By eigenvalue continuity only consecutive mergers occur in a limit of the layer. At any merged flag refine orthogonally, add small increasing traceless scalar offsets inside each larger block, and use a relative lift of this path fixing the initial metric. The matrices are in the target ball for sufficiently small offsets. A constant target path gives density of regular points at every point already on the target.

For the flag lifting, extend the given target matrix on the prescribed closed subset by convex extension, then compress to blocks of the prescribed continuous flag. For exact strata replace each block by its average times the identity; this preserves trace and does not increase the Frobenius norm. Near the prescribed subset the consecutive gaps remain positive. Interpolate there to a fixed strictly increasing small list of scalar blocks, of weighted trace zero, on the moving flag. At a fixed flag the gap inequalities are convex by the min--max formula. The resulting matrix family stays in \(D\), agrees on the prescribed subset, and has the required flag. Lemma~\ref{lift} realizes it by metrics. To obtain surjectivity on \(\pi_j\), lift a based sphere with its basepoint prescribed; to obtain injectivity for \(j<r\), lift a filling disk relative to its entire boundary. The corresponding point and interval arguments yield the assertions on path components.
\end{proof}

\section{An exact velocity test}
We return to the notation \(A,R,K,C,Q,P_R,P_C\) of Section~1, using either the trace-free map \(\Gamma\) or the full map \(F\) and the associated target. In the abstract statement below denote this chosen map by \(F:E\to W\). For a semialgebraic positive cone \(\Sigma\subset W\) (invariant under multiplication by positive scalars, not necessarily closed) define \(T_0 F^{-1}(\Sigma)\) to be the set of limits \(x_i/t_i\to v\) with \(F(x_i)\in\Sigma\), \(t_i\downarrow0\). In particular \(TS_\pi=T_0\Gamma^{-1}(\Sigma_\pi)\). The index condition allows the exact layer condition, and not merely its closure, to be imposed along a realizing curve.

\begin{theorem}\label{cone}
For analytic \(F\) satisfying the assumptions of Lemma~\ref{lift},
\[
 T_0F^{-1}(\Sigma)=
 \{v:(0,Av,Q(v))\in
 \overline{\{(t,B,H):t>0,\ B\in R,\ H\in C,\ B+tH\in\Sigma\}}\}.
\]
Each velocity is realized by a one-sided \(C^1\) curve, analytic and regular at positive parameters. For the full-multiplicity locus of \(\Gamma\) this gives \(v\in K,\ Q(v)=0\). For \(\Gamma\) and any proper splitting with \(\dim C=1\), the criterion reduces to \(Av\in\overline{\Sigma_\pi}\).
\end{theorem}

\begin{proof}
Necessity follows by taking \(B_i=P_RF(x_i)/t_i,\ H_i=P_CF(x_i)/t_i^2\) and applying Taylor expansion. Conversely use analytic semialgebraic curve selection at the indicated closure point. The first coordinate is \(t=s^k u(s)\), with \(k\ge1\) an integer and \(u\) an analytic unit satisfying \(u(0)>0\). The change of parameter \(s'=su(s)^{1/k}\) is a local real analytic diffeomorphism, so after renaming the parameter one has \(t=s^k\), \(B=B(s)\), \(H=H(s)\), with \(B(0)=Av\), \(H(0)=Q(v)\).

In range-straightened coordinates write the velocity as \((Av,z_v)\). The complementary quadratic part at this vector remains \(Q(v)\): the second derivative of a coordinate change contributes only through the first derivative of \(F\), whose projection onto \(C\) vanishes. Take \(a=s^kB(s), z=s^k z_v\). The complementary defect is \(G(a,z)-s^{2k}H(s)=O(s^{2k+1})\). For \(C\ne0\), choose one affine quadratic block \(J(w)\), as in \eqref{blocks}, with every coefficient vector in the joint kernel of the finitely many linear constraints
\[
 D^2G(0)[(Av,z_v),(0,\cdot)]=0 .
\]
Replace \(z\) by \(z+s^{k+1/2}J(w)\). The leading mixed second-order contribution of degree \(2k+1/2\) vanishes by these constraints. More explicitly, \(D_zG(a,z)J(w)=O(s^{k+1})\), since the linear term in \((a,z)\) is \(s^k D^2G(0)[(Av,z_v),(0,J(w))]=0\), and \(2k\ge k+1\). The mixed error after addition is \(O(s^{2k+3/2})\), while the leading quadratic correction is \(s^{2k+1}Q(J(w))=s^{2k+1}w\). Taylor terms of higher degree in the added correction have order strictly larger than \(2k+1\). Thus
\[
 \frac{G(a,z+s^{k+1/2}J(w))-s^{2k}H(s)}{s^{2k+1}}
\]
extends analytically in \(\sqrt{s}\) and \(w\), with value at \(s=0\) a constant plus \(w\). The analytic implicit function theorem gives a solution, regular for \(s>0\) because its derivative with respect to the correction variable is invertible after scaling. Returning to the original coordinates and to \(t\), the curve starts with \(tv+O(t^{1+1/(2k)})\) in convergent root powers; in particular it is \(C^1\) at zero. With \(C=0\) the range-straightened lift needs no correction. All blocks can be chosen smooth when the velocity belongs to the smooth metric space.

For \(\Sigma=\{0\}\) the stated criterion follows directly, recovering the zero-level cone in \cite[Theorem 6.8]{Nifa}. At positive corank it is not linear: if \(Q(q^+)=e_1\), \(Q(q^-)=-e_1\) and the polarization vanishes, \(q^++q^-\) and \(q^+-q^-\) lie in the cone, but their sum does not. Thus the full-multiplicity locus is not a \(C^1\) embedded submanifold there.

For the corank-one assertion let \(C=\mathbb R H_0\) in the trace-free target. For \(B_0=Av\in\overline{\Sigma_\pi}\) the functional \(\tr(H_0Y)\) takes both signs arbitrarily close to \(B_0\) within that closure. At zero, pair a nonconstant target spectrum with the eigenvalues of the trace-free \(H_0\) in all permutations. The pairings average to zero and are not all equal, since swapping two unequal values paired with unequal \(H_0\)-eigenvalues changes the sum; then rescale positively. If \([B_0,H_0]\ne0\), a derivative along the orthogonal conjugacy orbit gives both signs.

Otherwise the matrices commute. If some \(B_0\)-eigenspace has nonzero block trace of \(H_0\), perturb the distinct block eigenvalues while preserving total trace: the vector of block traces is not proportional to the vector of block sizes. If all block traces vanish, choose a block on which \(H_0\) is nonzero and another block. The first has positive and negative eigenvalues; the second has maximum nonnegative and minimum nonpositive. Rotating pairs of joint eigenvectors from these distinct blocks changes the pairing by the fixed block-eigenvalue difference times a difference of \(H_0\)-eigenvalues times the square of the sine of the rotation angle. Both signs are possible, and the block order is preserved. Approximate by exact-layer matrices without changing the sign. For \(\langle H_0,Q(v)\rangle\ne0\), choose such \(Y\to B_0\) of matching sign and put \(t=\langle H_0,Y\rangle/\langle H_0,Q(v)\rangle\); then \(P_CY/t=Q(v)\). For zero target choose \(t\to0\) more slowly than the pairing tends to zero. The general velocity criterion now proves sufficiency; its first-order limit already gives necessity.
\end{proof}

\section{Torus pairs and the first nonzero homology}
Consider unrestricted metric variations at a flat two-torus. Let \(\{\pm k_i\}_{i=1}^s\) be the frequency vectors of one positive eigenvalue, with \(s\ge4\), angles \(\phi_i\), and \(w_i=(\cos2\phi_i,\sin2\phi_i)\). The real eigenspace has dimension \(m=2s\).

\begin{theorem}\label{torus}
Set \(d=\dim C=s-3\). For the splitting \(\pi=(1,m-1)\) or its reversal the difference \(J=TS_\pi\setminus TS_{(m)}\) at the central metric is \(d\)-connected (that is, path connected with \(\pi_j=0\) for \(1\le j\le d\)) and \(H_{d+1}(J;\mathbb Z)=\mathbb Z/2\). At a regular metric with the same multiplicity this difference instead has fundamental group \(\mathbb Z/2\). The actual one-simple-eigenvalue stratum near the unstable torus also has fundamental group \(\mathbb Z/2\) in the neighborhoods of Theorem~\ref{main} for \(r=2\).
\end{theorem}

\begin{proof}
\emph{Step 1: the complementary projection.}
The torus obstruction calculation is classical; see \cite[Appendix B]{Nifa} and \cite[Section 4.2]{GK}. In cosine--sine pairs the cokernel consists exactly of matrices
\begin{equation}\label{coker}
 \operatorname{diag}(\alpha_i I_2)_{i=1}^s,\qquad
 \sum_i\alpha_i=0,\qquad \sum_i\alpha_i w_i=0.
\end{equation}
Indeed, contraction of the energy-minus-mass variation with a symmetric matrix \(c\) gives the tensor \(-T_c+(\tr_g T_c-\lambda f_c)g/2\), with \(T_c=\sum c_{ij}du_i\otimes du_j\) and \(f_c=\sum c_{ij}u_i u_j\). Its vanishing implies \(f_c=0\) by tracing in dimension two, and then \(T_c=0\); the converse follows from the same tensor. In the complex exponential basis a nonzero sum of circle frequencies uniquely determines its unordered pair: the nonzero midpoint determines the perpendicular chord, or the tangent point when the frequencies coincide. Hence \(f_c=0\) removes all products except opposite-frequency products. Returning to the real basis gives scalar pairs; the constant term and \(T_c\) give \eqref{coker}. The \(w_i\) are distinct circular points, so any three are affinely independent and \(d=s-3\).

Let \(D\) be the \(3\times s\) matrix with columns \((1,w_i^\top)^\top\). If \(X\) is a symmetric trace-free cluster matrix and \(r_i=\tr(X_{ii})/2\) is its \(i\)-th diagonal two-by-two block average, then
\begin{equation}\label{projection}
 P_C X=\operatorname{diag}(\alpha_i I_2),\qquad
 \alpha=r-D^\top(DD^\top)^{-1}Dr,\quad r=(r_i)_{i=1}^s.
\end{equation}
Indeed the off-diagonal and block trace-free parts are orthogonal to \(C\); orthogonal projection of the vector of block averages onto \(\ker D\) uses this ordinary Euclidean formula (both scalar-block inner products carry the same factor of two).

\emph{Step 2: the marked pair.}
For \(\pi=(1,m-1)\) the nonzero target rays are \(a(I/m-uu^\top)\) with \(|u|=1,\ a>0\); the reversal uses their negatives. Write \(u=(u_1,\ldots,u_s)\), \(u_i\in\mathbb R^2\), using the paired frequency coordinates here rather than the eigenfunction basis. Their section in \(R\) consists of those \([u]\in\mathbb{RP}^{m-1}\) for which
\begin{equation}\label{polygon}
 |u_i|^2=s^{-1}+\langle z,w_i-\bar w\rangle,\qquad
 z\in\mathbb R^2,\quad \bar w=s^{-1}\sum_i w_i.
\end{equation}
This follows from \eqref{coker} since the vector of squared coordinate lengths is in the row space of \(D\) and sums to one. Call this section \(\mathcal L\). The inequalities in \eqref{polygon} define a bounded convex polygon: \(\bar w\) is interior to the convex hull of the \(w_i\), all of which are vertices, and the polygon is its translated, scaled, negated polar. Each inequality therefore corresponds to an actual edge. A nonzero affine function on a circle has at most two zeros, so at most two coordinate pairs \(u_i\) vanish.

The map \(u\mapsto P_C(uu^\top-I/m)\) has surjective differential on the sphere at every point of its zero set. Otherwise a nonzero \(c\in C\) would have \(cu\) parallel to \(u\). The zero pairing with \(uu^\top-I/m\) would imply \(cu=0\) since \(\tr c=0\). The coefficients \(\alpha_i\) of \(c\) could then be supported only on the at most two zero pairs; \eqref{coker} forces them all to vanish. The submersion theorem therefore realizes every sufficiently small complementary projection near each such point.

At a nonzero first-order ray \(B_0=a_0(I/m-u_0u_0^\top)\in R\), keep \(a_0>0\) fixed and choose \(u(t)\to u_0\) with \(P_C(I/m-u(t)u(t)^\top)=tQ(v)/a_0\). Then the complementary component of the ray divided by \(t\) equals \(Q(v)\), as required in Theorem~\ref{cone}. At first-order zero put \(a(t)=\sqrt t\) and choose \(u(t)\) near a point of the section with
\[
 P_C(I/m-u(t)u(t)^\top)=\sqrt t\,Q(v).
\]
The range component of the scaled ray is \(O(\sqrt t)\), hence tends to zero, while
\(t^{-1}P_C[a(t)(I/m-u(t)u(t)^\top)]=Q(v)\).
For the reversal the same argument uses the negative ray and sign-reversed projection. This proves sufficiency for all velocities with \(Av\) in the ray cone in \(R\); necessity is its first-order limit. Splitting off a right inverse of \(A\) identifies the marked tangent pair with
\begin{equation}\label{marked}
 \bigl(K\times\operatorname{Cone}(\mathcal L),\
       \{z\in K:Q(z)=0\}\times\{\text{apex}\}\bigr),
\end{equation}
where \(\operatorname{Cone}\) uses nonnegative radii.

\emph{Step 3: topology of the section and the complement.}
Before dividing by simultaneous sign, the section is the quotient of the polygon times \(s\) phase circles, with the corresponding phase collapsed along each edge. This space is connected and smooth by the differential computation above. Each vanishing coordinate pair has real codimension two in it: its two tangent coordinates at zero are unconstrained, and the remaining constraint differential is onto. By transversality every loop can avoid these finitely many zero sets. The remaining interior is the product of the polygon's interior and the phase circles, whose loops are generated by the circles. Each such circle contracts by moving its base to the corresponding edge and collapsing that phase. The connected simply connected cover is acted on freely by simultaneous sign, so \(\pi_1(\mathcal L)=\mathbb Z/2\).

Put \(K^*=\{z\in K:Q(z)\ne0\}\). The map \(Q:K^*\to C\setminus\{0\}\) is a weak homotopy equivalence, as also follows from the quadratic-model results of \cite[Theorem 8.4]{Nifa}. To see it using Lemma~\ref{lift}, take sphere and disk lifting data, rescale all source data by a common small positive factor and all target data by its square, lift in the local neighborhood, and undo the scaling. Thus \(K^*\) has the reduced integral homology of \(S^{d-1}\), including its components at \(d=1\).

Cover \(J\) in \eqref{marked} by \(K\) times the punctured cone and \(K^*\) times the entire cone. These retract to \(\mathcal L\) and \(K^*\), respectively; their intersection retracts to \(K^*\times\mathcal L\), and its inclusions agree up to homotopy with the two factor projections. For \(d\ge2\) the intersection is path connected and van Kampen eliminates both factors' loops. For \(d=1\) the second open set has two components, each meeting the first in a connected intersection, and adjoining them successively gives the same conclusion. So \(J\) is path connected and simply connected.

In positive homological degrees the projections onto the two factors are jointly surjective, and the torsion-free homology of \(K^*\) allows the K\"unneth formula to identify their kernel as the tensor product of the reduced homology groups. In degree zero the map from the intersection is injective, also for \(d=1\), since \(\mathcal L\) is connected and the components of \(K^*\) map bijectively to those of the second open set. Mayer--Vietoris therefore gives
\[
 \widetilde H_j(J;\mathbb Z)
     \cong\widetilde H_{j-d}(\mathcal L;\mathbb Z),\qquad j>0
\]
with negative degrees interpreted as zero. Using \(H_1(\mathcal L;\mathbb Z)=\mathbb Z/2\) and applying Hurewicz successively yields \(d\)-connectedness and \(H_{d+1}(J;\mathbb Z)=\mathbb Z/2\).

At a regular metric the punctured splitting cone is a contractible factor times \(\mathbb{RP}^{m-1}\), which has fundamental group \(\mathbb Z/2\). The actual unstable stratum also maps to \(\mathbb{RP}^{m-1}\), so Theorem~\ref{main} with \(r=2\) gives its fundamental group. Thus the invariant distinguishes the marked pairs at the central and regular metrics, while the actual strata have the same fundamental group. On the square torus of period \(2\pi\), the frequency levels \(5\) and \(25\) have four and six opposite pairs, respectively, exhibiting first nonzero reduced homology in degrees two and four. The homeomorphism question for the cones without the full-multiplicity marking remains open.
\end{proof}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}